\documentclass[11pt]{amsart}

\usepackage{amssymb,verbatim}
\usepackage{amsmath,amsfonts}
\usepackage[mathscr]{euscript} % make a nice \Net
\usepackage{amsthm}
\usepackage{url}
\usepackage{graphicx} %to include figure
\usepackage{enumitem} %to use nice enumeration with changed indent
\usepackage{lmodern,tikz,booktabs,needspace}
\usepackage{hyperref}

\hypersetup{colorlinks} %so the links look nicer
\IfFileExists{bbm.sty}{\usepackage{bbm}}{}
\usepackage{bm} % for bold greek letter
\usepackage{mathrsfs} %to use \mathscr
\usepackage{cancel} %to make sout to cross things out

\IfFileExists{todonotes.sty}{\usepackage[colorinlistoftodos]{todonotes}}{}

\RequirePackage{cleveref}
\usepackage{hypcap}
\hypersetup{colorlinks=true, citecolor=darkblue, linkcolor=darkblue}
\definecolor{darkblue}{rgb}{0.0,0,0.7}
\newcommand{\darkblue}{\color{darkblue}}

\definecolor{darkred}{rgb}{0.68,0,0}

\definecolor{darkgreen}{rgb}{0,.28,0}

\definecolor{magenta}{rgb}{.36, 0, .36}

\newcommand{\defn}[1]{\emph{\darkblue #1}}

\setlist[enumerate]{
	label=\textnormal{({\roman*})},
	ref={\roman*}}

\makeatletter
\def\th@plain{%
	\thm@notefont{}% same as heading font
	\itshape % body font
}
\def\th@definition{%
	\thm@notefont{}% same as heading font
	\normalfont % body font
}
\makeatother

\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}

\newtheorem*{claim*}{Claim}

\newtheorem{prop}[thm]{Proposition}

\newtheorem{conv}[thm]{Convention}

\theoremstyle{definition}

\numberwithin{figure}{section}
\numberwithin{equation}{section}

\def\zz{\mathbb Z}
\def\nn{\mathbb N}

\def\sm{\smallsetminus}

\def\<{\langle}
\def\>{\rangle}

\def\y{ {\text {\rm y}  } }

\def\0{{\mathbf 0}}

\def\.{\hskip.06cm}
\def\ts{\hskip.03cm}

\def\.{\hskip.06cm}
\def\ts{\hskip.03cm}

\newcommand{\textsu}[1]{\textup{\textsf{#1}}}

\newcommand{\ComCla}[1]{\textup{\textsu{#1}}}
\newcommand{\sharpP}{\ComCla{\#P}}

\hypersetup{pdftitle={Counting domino tilings of three-dimensional Young diagrams},
 pdfauthor={Igor Pak}}
\title[Domino tilings of three-dimensional Young diagrams]
{Counting domino tilings of\\ three-dimensional Young diagrams}
\date{December 29, 2026}
\author[\ts Igor Pak]{Igor Pak}
\address[Igor Pak]{Department of Mathematics, UCLA,  Los Angeles, CA 90095.}
\email{\texttt{pak@math.ucla.edu}}

\begin{document}

\begin{abstract}
We prove that counting domino tilings of three-dimensional Young
diagrams is \ts $\sharpP$-complete, even when the second layer is a
rectangle of width two.  This proves a conjecture of the author
and answers a question of Pak and Yang on contractible regions in
two layers.  The main ingredient is a construction of planar Young
diagrams with prescribed entries of the inverse Kasteleyn matrix
modulo a prime.  Only the last antidiagonal of the diagram varies.
\end{abstract}

\maketitle
\vskip-1.5cm

\section{Introduction}\label{s:intro}

\subsection{Main result}
In the plane one can count the domino tilings of any finite region
in polynomial time.  How much does a second layer change the problem?

Let \ts $\nn=\{1,2,\ldots\}$ \ts and \ts $[n]=\{1,\ldots,n\}$.
Identify a \defn{cell} \ts $(x,y,z)\in\nn^3$ \ts with the unit cube
$[x-1,x]\times[y-1,y]\times[z-1,z]$.  A \defn{three-dimensional
Young diagram} is a finite nonempty order ideal \ts $\Lambda\subset\nn^3$.
In other words, if $(x,y,z)\in\Lambda$, then so is every
$(i,j,k)\in\nn^3$ with $i\le x$, $j\le y$ and $k\le z$.
The \defn{height} of $\Lambda$ is the largest third coordinate of
a cell.  A \defn{domino tiling} is a partition of the cells into
pairs sharing a face.  In the plane we use the analogous definitions,
pairing squares that share an edge.  A \defn{staircase} consists
of all cells $(x,y)\in\nn^2$ with $x+y\le k$ for some fixed $k$.

We list all cells explicitly, as in the
unary input model of~\cite[\S13.5]{Pak24}.  We use deterministic
polynomial time Turing reductions.  Our main result proves the
conjecture in~\cite[\S13.5~(2)]{Pak24}, even for height two.  
It also answers a question of Pak and Yang~\cite[\S8.8]{PY13}.

\smallskip
\begin{thm}\label{main}
Counting domino tilings of three-dimensional Young diagrams of
height two is \ts $\sharpP$-complete.  This remains true when
the top layer is a $2\times L$ rectangle and the bottom layer is
a staircase together with a subset of cells on the next antidiagonal.
\end{thm}

\smallskip

\subsection{Background}\label{ss:background}
In every dimension, domino tilings are perfect matchings of the
bipartite graph whose vertices are the cells and whose edges join
cells sharing a facet.  Thus tileability can be decided in polynomial
time~\cite{HK73}.  In the plane, the Fisher--Kasteleyn--Temperley
method also gives a polynomial time algorithm for counting domino
tilings~\cite{Kas61,TF61,Kas63,Kas67}, see e.g.~\cite{Ken09}.
In particular, this applies to every ordinary Young diagram.
Counting all matchings of a planar graph is already
$\sharpP$-complete~\cite{Jer87}.  For the approximation problem,
the algorithm of Jerrum, Sinclair and Vigoda~\cite{JSV04} gives a
fully polynomial randomized approximation scheme for the number
of perfect matchings of any bipartite graph.

A three-dimensional Young diagram is the solid diagram of a plane partition.
The classical correspondence with lozenge tilings of a hexagon
enumerates all such diagrams in a given box, see e.g.~\cite{CLP98}.
Here we fix one diagram and count its domino tilings.
A related conjecture in~\cite[\S13.5~(1)]{Pak24} concerns counting
linear extensions of the coordinatewise order on the same diagrams,
again even for height two.

Valiant~\cite[Prop.~8]{Val79b} proved an algebraic completeness
theorem for the perfect matching polynomial of the
$2\times n\times n$ grid over fields of characteristic different
from two.  In that setting each edge has its own variable, so one
can delete edges individually by setting their weights to zero.
For domino tilings one has to take the induced graph on the chosen
cells, with all edge weights equal to one.
Pak and Yang~\cite[Thm.~1.4]{PY13} proved $\sharpP$-completeness
for contractible three-dimensional regions.  Their construction uses four layers.
If two side lengths of the bounding box are fixed, a transfer matrix
counts the tilings in polynomial time~\cite[\S8.8]{PY13}.
For regions with two simply connected layers, Milet and
Saldanha~\cite{MS15} studied a different question, the connectivity
of tilings under local moves.

Deleting vertices on a single face of a planar graph gives
perfect matching counts satisfying Pfaffian identities~\cite{Ciu15,GJL16}.
For bipartite graphs these counts are maximal minors of one
matrix, up to a common factor~\cite{Lam15}.  This result goes
back to Kuo's graphical condensation~\cite{Kuo04}.
For the general theory of weighted planar graphs with prescribed
matching counts at the boundary, see~\cite{CG14}.
In a different direction, Chan and Pak~\cite[Thm.~3.1]{CP24}
constructed a planar lattice region with exactly $k$ domino tilings
using $O(\log k)$ cells, for every $k\ge 2$.
Our proof requires simultaneous control of many boundary counts
modulo a prime.  We obtain this by varying only the last antidiagonal
of the bottom layer.

The starting point of our reduction is Ivanov's identity~\cite{Iva17}
expressing the permanent as an exterior product of sums of two
decomposable bivectors.  See also Gurvits's hardness theorem for
mixed discriminants of positive semidefinite matrices of rank
two~\cite{Gur05}, and its application in~\cite[\S III]{Iva17}.
Pak and Soskin~\cite{PS26} use Ivanov's construction to prove
$\sharpP$-hardness of evaluating certain Temperley--Lieb immanants.
We explain the analogy with our reduction in~$\S$\ref{ss:TL}.

\smallskip

\subsection{Idea of the proof}
The two layers overlap in a $2\times L$ rectangle.  Cutting along
its boundary leaves a planar region and a $2\times 2\times L$ strip.
In Section~\ref{s:oracle} we sum over the dominoes crossing the cut.
Up to a common factor, the planar counts are maximal minors of
a matrix.  The strip determines the coefficient of each minor.

In Section~\ref{red:strip} we use four cells in a short segment
of the strip to encode a sum of two exterior products.
By Ivanov's identity this gives a reduction from the permanent
in Section~\ref{red:permanent}, provided we can choose the matrix
freely over a finite field.  For this we combine interpolation
with a construction in Section~\ref{s:staircase}.  A cancellation for Delannoy paths
modulo a prime allows us to prescribe the boundary data by
exchanging cells on the last antidiagonal of a staircase.

\medskip

\section{Reduction to a polynomial in minors}\label{s:oracle}

\subsection{The regions}\label{ss:regions}
For an even integer $L\ge 2$, let $Q=[L]\times[2]$.  We use only
three-dimensional Young diagrams of the form
\begin{equation}\label{eq:shape}
\Lambda(\lambda)\ :=\ (\lambda\times\{1\})\,\cup\,(Q\times\{2\}),
\qquad
\lambda\ =\ \big\{(x,y)\in\nn^2:x+y<2q\big\}\,\cup\,V,
\end{equation}
where $q$ is an integer with $2q>L+4$ and $V\subseteq\{(x,y)\in\nn^2:
x+y=2q\}$.  In particular, $Q\subseteq\lambda$.  Define
\[
 C\,=\,\lambda\sm Q,\qquad R\,=\,Q\times[2],
 \qquad U\,=\,\big((1,3),\ldots,(L,3),(L+1,2),(L+1,1)\big).
\]
The ordered set $U$ consists of all cells of $C$ adjacent to $Q$,
listed along the boundary of $C$ (see Figure~\ref{fig:region}).
Write $Z(S)$ for the number of domino tilings of a set of cells $S$
in two or three dimensions.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.36]
  \foreach \x in {1,...,12}{
    \foreach \y in {1,...,12}{
      \ifnum\numexpr\x+\y\relax<14
        \fill[black!8] (\x-1,\y-1) rectangle (\x,\y);
        \draw[black!55,thin] (\x-1,\y-1) rectangle (\x,\y);
      \fi
    }
  }
  \foreach \x in {1,3,4,8,10,12}{
    \pgfmathtruncatemacro{\y}{14-\x}
    \fill[black!25] (\x-1,\y-1) rectangle (\x,\y);
    \draw[black!65,thin] (\x-1,\y-1) rectangle (\x,\y);
  }
  \foreach \x in {1,...,6}{
    \foreach \y in {1,2}{
      \fill[blue!16] (\x-1,\y-1) rectangle (\x,\y);
      \draw[black!65,thin] (\x-1,\y-1) rectangle (\x,\y);
    }
    \fill[darkred] (\x-.5,2.5) circle (.13);
  }
  \foreach \y in {1,2}{\fill[darkred] (6.5,\y-.5) circle (.13);}
  \draw[darkred,thick] (.5,2.5)--(6.5,2.5)--(6.5,.5);
  \node[fill=blue!16,inner sep=1pt] at (3,1) {$Q$};
  \node[fill=black!8,inner sep=1pt] at (3,6) {$C$};
  \node[anchor=west,darkred,fill=black!8,inner sep=1pt] at (7.2,2.5) {$U$};
  \draw[->,thick] (-.5,-.5)--(12.9,-.5) node[right] {$x$};
  \draw[->,thick] (-.5,-.5)--(-.5,13.9) node[above] {$y$};
  \begin{scope}[shift={(15.5,4.5)}]
    \foreach \x in {1,...,6}{
      \foreach \y in {1,2}{
        \fill[blue!16] (\x-1,\y-1) rectangle (\x,\y);
        \draw[black!65,thin] (\x-1,\y-1) rectangle (\x,\y);
      }
    }
    \node[fill=blue!16,inner sep=1pt] at (3,1) {$Q$};
    \node[anchor=north] at (3,-.4) {top layer};
  \end{scope}
  \node[anchor=north] at (6,-1.1) {bottom layer};
\end{tikzpicture}
\caption{The two layers of $\Lambda(\lambda)$ for $L=6$, $q=7$.
Red dots mark the cells of $U$.  Dark gray cells form the set $V$
on the last antidiagonal.}
\label{fig:region}
\end{figure}

Color a planar cell $(x,y)$ even or odd according to the parity of
$x+y$.  Let $E$ and $O$ be the sets of even and odd cells in $U$,
respectively.  Both have size $d=L/2+1$.  All subsets of $U$ in matrix
subscripts are ordered as in $U$.  For $S\subseteq U$, write $b_R(S)$
for the number of tilings of $R$ after deleting, for each cell of $S$,
the cell of $Q\times\{1\}$ adjacent to it.  In case two cells in $S$
are adjacent to the same cell of $Q\times\{1\}$, set $b_R(S)=0$.
Every tiling of $\Lambda(\lambda)$ specifies exactly the set $S$ of
cells paired across the boundary between $C\times\{1\}$ and $R$.
Consequently,
\begin{equation}\label{eq:split}
 Z(\Lambda(\lambda))\ =\ \sum_{S\subseteq U}\,b_R(S)\,Z(C\sm S).
\end{equation}

\smallskip

\subsection{Planar boundary data}\label{ss:boundary}
We use a signed bipartite adjacency matrix $K_A$ of a planar region
$A\subset\nn^2$, with rows indexed by odd cells and columns indexed
by even cells.  For an edge from an even cell $(x,y)$ to an adjacent
odd cell, assign sign $+1$ if the odd cell is $(x+1,y)$ when $x\ge y$,
or $(x,y-1)$ when $x<y$.  Every other edge has sign $-1$.
Nonadjacent entries are zero.

Every unit square in the grid graph has exactly one positive edge.
Indeed, if its even cells are the southwest and northeast corners,
they have the same value of $x-y$, hence the same direction.
If the even cells are the northwest and southeast corners, both
possible positive edges at the northwest corner lie on the square,
and neither possible positive edge at the southeast corner lies on it.
For each of $\lambda$, $C$ and $Q$, every omitted lattice vertex
is connected to the exterior through omitted vertices.  Thus all
bounded faces are unit squares.  Our signs satisfy the Kasteleyn
condition that the product around every bounded face of length $2k$
is $(-1)^{k-1}$.  If $A$ is any of these three regions with equally
many cells of both colors, all nonzero terms of the determinant
have the same sign~\cite{Kas67,Ken09}.  In particular,
\begin{equation}\label{eq:kast}
 Z(A)\ =\ |\det K_A|.
\end{equation}

Let $(F_j)$ be the Fibonacci sequence, with $F_1=F_2=1$ and
$F_{j+2}=F_{j+1}+F_j$.
Let $p>4d+7$ be a prime which does not divide $F_{L+1}$.  In what
follows we perform linear algebra over the field $\mathbb F_p$.
The usual recurrence for tilings of the $2\times L$ rectangle gives
$Z(Q)=F_{L+1}$, so $K_Q$ is invertible.  Denote the two color classes
of $Q$ by $Q_{\mathrm{even}}$ and $Q_{\mathrm{odd}}$.  Define
\[
 B\ :=\ (K_{\lambda})_{O,Q_{\mathrm{even}}}\,
      K_Q^{-1}\,(K_{\lambda})_{Q_{\mathrm{odd}},E}.
\]
This fixed matrix, with rows indexed by $O$ and columns by $E$,
records the effect of eliminating $Q$ from $K_\lambda$.

\smallskip

\begin{lemma}\label{pl:boundary}
For every $d\times d$ matrix $X$ over $\mathbb F_p$ satisfying
$\det(I-BX)\ne 0$, one can construct, in time polynomial in $p$ and
$L$, a diagram $\lambda$ as in \eqref{eq:shape} of area $O(p^8)$,
such that $K_C$ is invertible and
\[
 (K_C^{-1})_{E,O}\,=\,X.
\]
\end{lemma}

\smallskip

\subsection{From the inverse matrix to minors}
We defer the proof of Lemma~\ref{pl:boundary} to Section~\ref{s:staircase}.
Write $E\triangle S$ for the symmetric difference.  For a matrix $M$ with $d$ rows whose columns are indexed by $U$, write $M_I$ for
its submatrix on columns $I$.  We set $\det M_I=0$ if $|I|\ne d$.

\smallskip

\begin{lemma}\label{sec:oracle-lemma}
Assume the hypotheses on $L$ and $p$ above.  Given an arbitrary
$d\times(L+2)$ matrix $M$ over $\mathbb F_p$, one can evaluate
\begin{equation}\label{eq:minorpoly}
 \Phi(M)\ :=\ \sum_{S\subseteq U}\, b_R(S)\,\det M_{E\triangle S}
\end{equation}
in time polynomial in $p$ and $L$, using an oracle for the number
of domino tilings of diagrams of the form~\eqref{eq:shape}.
\end{lemma}

\begin{proof}
Suppose $K_C$ is invertible over $\mathbb F_p$.  Then $Z(C)\ne 0$ in this field by \eqref{eq:kast}.
The planar bipartite boundary measurement theorem
\cite[Thm.~2.1]{Lam15} gives a $d\times(L+2)$ matrix $Y$ with
$Y_E=I_d$ such that
\begin{equation}\label{eq:boundary}
 \det Y_{E\triangle S}\ =\ \frac{Z(C\sm S)}{Z(C)}
 \qquad\text{for all }S\subseteq U.
\end{equation}
To apply the theorem, color the even cells black and the odd cells
white.  Attach to each cell in $U$ a boundary vertex of degree one
and of the opposite color, preserving the indicated boundary order.  A matching covering all interior
vertices in the new graph uses the boundary edges indexed by $S$
precisely when its other edges tile $C\sm S$.  Thus the used black boundary vertices
are indexed by $O\cap S$ and the unused white ones by $E\sm S$.
Their union has index set $E\triangle S$.  By the theorem these counts are maximal minors of one real matrix.
If $|E\triangle S|\ne d$, the colors in $C\sm S$ are unbalanced,
so the count is zero.  Since the coordinate indexed by $E$
is nonzero, left multiplying by the inverse of the submatrix on
$E$ gives~\eqref{eq:boundary} over the reals.  By Cramer's rule
each entry is an integer divided by $Z(C)$.  The identities hold over $\mathbb F_p$
by reduction modulo $p$.

Index the rows of $Y$ by $E$.  If $e\in E$ and $o\in O$, let $h$
be the number of elements of $E$ strictly between $e$ and $o$ in $U$.
Expanding the minor obtained by replacing $e$ with $o$ gives
$Y_{e,o}=(-1)^h Z(C\sm\{e,o\})/Z(C)$.  Moreover, there is a
fixed sign $\varepsilon_{eo}\in\{1,-1\}$ such that
\[
 \frac{Z(C\sm\{e,o\})}{Z(C)}
 \ =\ \varepsilon_{eo}\,(K_C^{-1})_{e,o}.
\]
To see this, add an edge of variable weight $z$ between $e$ and $o$
outside the boundary path
\[
 (1,3),\ldots,(L+1,3),(L+1,2),(L+1,1).
\]
If the subpath from $e$ to $o$ has length $s$, the new face has
length $s+1$.  Assign the new edge the sign $\varepsilon_{eo}$
given by $(-1)^{(s-1)/2}$ times the product of the signs
along the subpath.  The face then satisfies the Kasteleyn condition,
including when $s=1$ and the edge is parallel to an existing edge.
The determinant of the new matrix is, up to sign,
$Z(C)+zZ(C\sm\{e,o\})$.  Dividing by its constant term gives
$1+z\varepsilon_{eo}(K_C^{-1})_{e,o}$ by cofactor expansion,
which proves the identity.

Combining the two signs, each free entry of $Y$ is a fixed
signed entry of $X=(K_C^{-1})_{E,O}$.  This gives a bijective
linear correspondence between the $d^2$ entries of $X$ and
the free entries of $Y$.  For any $M$ with $M_E=I_d$ take
$X$ corresponding to $M$.  If $\det(I-BX)\ne 0$, construct
$\lambda$ by Lemma~\ref{pl:boundary}.  By \eqref{eq:split}
and \eqref{eq:boundary}, the desired value is
\[
 \Phi(M)\ =\ \frac{Z(\Lambda(\lambda))}{Z(C)}.
\]
One oracle call gives the numerator.  Its denominator is computed
in polynomial time using \eqref{eq:kast} over the integers,
then reduced modulo $p$.

To remove the restriction on $X$, replace $X$ by $tX$ for
$t\in\mathbb F_p$.  The corresponding matrix $Y(t)$ has
$Y(t)_E=I_d$ and $Y(t)_O=tM_O$.  The polynomial
$\det(I-tBX)$ has degree at most $d$ and constant coefficient~$1$.
At most $d$ values of $t$ are excluded.  Evaluate $\Phi(Y(t))$
at $d+1$ admissible values and interpolate this polynomial of degree
at most $d$ to obtain its value at $t=1$.

Finally, for general $M$ with $M_E$ invertible, use
\[
 \Phi(M)\ =\ \det M_E\cdot\Phi(M_E^{-1}M).
\]
If $M_E$ is singular, add $tI_d$ to the submatrix $M_E$,
leaving the other columns unchanged.  The determinant of
$M_E+tI_d$ is monic of degree $d$, and $\Phi$ has degree at most
$d$ in $t$.  Interpolate from at least $d+1$ parameters for which
the submatrix is invertible, and evaluate at $t=0$.  In both
interpolations $p>2d$ suffices, and the two together require
at most $(d+1)^2$ oracle calls.
\end{proof}

\medskip
\section{The three-dimensional strip}\label{red:strip}

We choose the columns of $M$ so that the sum~\eqref{eq:minorpoly}
factors in the exterior algebra.  The key is a segment of the strip
with four distinguished positions.  Each segment will contribute an
arbitrary expression of the form $u\wedge v+w\wedge z$.

\smallskip
\subsection{A transfer matrix}\label{red:transfer}
Consider the strip~$R=[L]\times[2]\times[2]$.  First consider terms of~\eqref{eq:minorpoly} for which neither
$(L+1,1)$ nor $(L+1,2)$ belongs to $S$.  We will enforce this
restriction by choosing two columns of $M$.  For~$x\in[L]$, write
$w_x=1$ if the cell~$(x,2,1)$ is paired with~$(x,3,1)$, and
$w_x=0$ otherwise.  Denote by~$b(w)$ the number of tilings of the
strip after deleting the cells specified by the ones in~$w$.
Thus~$b(w)=b_R(S)$ for~$S=\{(x,3): w_x=1\}$.

Label the four cells of a transverse square cyclically by~$1,2,4,8$,
starting with~$(x,2,1)$.  Encode a subset of the square by the sum
of its labels.  For~$e\in\{0,1\}$, define a matrix~$T_e$ indexed by
these $16$~subsets.  Its entry~$T_e(I,J)$ is zero unless the three subsets
encoded by $I,J,e$ are pairwise disjoint.  Here $0$ encodes the
empty set and $1$ the cell $(x,2,1)$.  For disjoint subsets the entry counts
tilings of the square with these three subsets removed.  This number
is~$2$ for the full square, $1$ for the empty square or two adjacent
cells, and~$0$ in all other cases.  Here~$I$ and~$J$ record the cells
paired with the preceding and the following square, respectively.
Thus, for a binary word~$w=w_1\ldots w_L$, we have
\[
 T_w\ :=\ T_{w_1}\cdots T_{w_L}\,,
 \qquad
 b(w)\ =\ T_w(0,0)\,.
\]

Consider the words
\[
 P\ =\ 101\,,\qquad D\ =\ 1010101\,,\qquad
 G\ =\ {*}\,0\,{*}\,0\,0\,{*}\,0\,{*}\,,
\]
where each star can be replaced by either~$0$ or~$1$.  Let~$e_i$
denote the coordinate vector indexed by subset~$i$.  We have
\begin{equation}\label{red:separator}
 T_D\ =\ 16\,e_{10}e_{10}^{\mathsf T}\,,
 \qquad
 T_P(0,10)\ =\ T_P(10,0)\ =\ 2\,.
\end{equation}
Indeed, the four deleted cells of~$D$ have the same checkerboard color.
To restore the color balance, both end squares must lose both cells
of the other color, the subset~$10=2+8$.  The rule above gives
$T_P e_{10}=2e_0+e_6+e_{12}$.  Each $T_e$ is symmetric, so the palindrome $P$ gives a
symmetric matrix $T_P$.  Writing $a=T_P e_{10}$, we obtain
$T_D(10,10)=a^{\mathsf T}T_0a=16$ since $D=P0P$.

Number the stars of~$G$ from left to right.  For~$S\subseteq[4]$,
denote by~$f_S$ the entry~$T_G(10,10)$ when precisely the stars
in~$S$ are ones.  Suppressing braces and commas in the subscripts,
the nonzero entries are
\begin{equation}\label{red:weights}
 f_{\varnothing}=1\,,\quad f_{13}=f_{24}=15\,,\quad
 f_{14}=85\,,\quad f_{23}=3\,,\quad f_{1234}=66\,.
\end{equation}
For completeness, the four products~$v_{ij}:=T_{i0j0}^{\mathsf T}e_{10}$
are given by
\[
\begin{aligned}
 v_{00}&=e_{10}\,, & v_{01}&=e_2+e_8+e_{11}\,,\\
 v_{10}&=6v_{01}-3e_{11}+2e_{14}\,, &
 v_{11}&=6e_0+3(e_3+e_9)+2(e_6+e_{12}+e_{15})\,.
\end{aligned}
\]
For star values~$i,j,k,\ell$, the desired entry is the scalar product
$v_{ij}^{\mathsf T}v_{\ell k}$, by reflection of the last four squares.

\smallskip
\subsection{The contribution of a block}\label{red:form}
Take~$m\ge 1$ and consider the word
\begin{equation}\label{red:word}
 W\ =\ P\,(DGD)^m\,P\,,\qquad L\ =\ 22m+6\,,
 \qquad d\ =\ L/2+1\ =\ 11m+4\,.
\end{equation}
Let $w$ be the binary word obtained from $W$ by assigning ones
to the stars indexed by $S_j\subseteq[4]$ in the $j$-th copy of $G$,
and zeros to the other stars.  Each copy of $D$ forces the same
subset $10$ on both sides.  Thus~\eqref{red:separator} gives
\begin{equation}\label{red:factor}
 b(w)\ =\ 4\cdot 256^m\,\prod_{j=1}^m f_{S_j}\,.
\end{equation}

Recall that a set~$S$ of boundary cells paired with the strip contributes
the minor of~$M$ on the columns~$E\triangle S$, in boundary order,
where~$E$ consists of the even cells.  At a fixed digit $0$ we must select the column precisely when its
cell is even.  At a fixed digit $1$ we must select it precisely when
its cell is odd.  Treat the last two cells of $U$ as fixed zeros.
In each copy of~$G$, the stars have positions~$11,13,16,18$ plus a
multiple of~$22$.  Thus, among the four boundary cells~$(x,3)$,
the first two are even and the last two are odd.  There are~$4m+2$
fixed ones of each color.  Indeed the two copies of~$D$ in each
block start in opposite parities, as do the two copies of~$P$.
Among the fixed positions, $d-2m$ are even.  The fixed ones remove as many even columns as they add odd
columns.  Thus $d-2m$ fixed columns are required in the minor.

Use the first~$d-2m$ standard basis vectors of~$\mathbb F_p^d$ for
these required columns, in their order, and use zero columns for
all remaining fixed positions.  Every nonzero maximal minor must
use all the required columns, since the star columns will lie in
the complementary coordinate space~$V=\mathbb F_p^{2m}$.
For a star with prescribed vector~$v\in V$, use the column~$(-1)^b v$,
where~$b$ is the number of required fixed columns to its right.
This sign accounts for moving all the required columns to the front
of the minor.  The minor is now the determinant of the $2m$ selected star vectors
in their original order.

For an ordered basis $c_1,\ldots,c_{2m}$ of $V$, let
$[\mathrm{vol}]$ denote the coefficient of
$c_1\wedge\cdots\wedge c_{2m}$.  Recall that
$[\mathrm{vol}]\,(u_1\wedge\cdots\wedge u_{2m})$ is the determinant
of the columns $u_1,\ldots,u_{2m}$ in that basis.

In a block with prescribed vectors~$v_1,\ldots,v_4$, the selected
positions are~$\{1,2\}\triangle S_j$.  By~\eqref{red:weights}, every
nonzero term uses two positions.  Summing their contributions in
$\bigwedge^2 V$ gives
\begin{equation}\label{red:bivector}
\begin{aligned}
 \omega\ &=\
 v_1\wedge v_2+3\,v_1\wedge v_3+15\,v_1\wedge v_4
 +15\,v_2\wedge v_3+85\,v_2\wedge v_4+66\,v_3\wedge v_4\\
 &=\
 (v_1-15v_3-85v_4)\wedge(v_2+3v_3+15v_4)
 \,+\,36\,v_3\wedge v_4\,.
\end{aligned}
\end{equation}
For~$p>3$ this realizes any prescribed sum
$u\wedge v+w\wedge z$.  Indeed, take~$v_3=w$, $v_4=z/36$,
and choose~$v_1,v_2$ so that the two parenthesized vectors
are~$u,v$, respectively.  In particular, a single decomposable
element is allowed.

By multilinearity of the exterior product and~\eqref{red:factor},
for any $m$ such elements $\omega_1,\ldots,\omega_m$ we have
constructed a matrix $M$ satisfying
\begin{equation}\label{red:wedge}
 \Phi(M)\ =\ 4\cdot 256^m\,
 [\mathrm{vol}]\,(\omega_1\wedge\cdots\wedge\omega_m)\,.
\end{equation}

\medskip
\section{Reduction from the permanent}\label{red:permanent}

\subsection{Ivanov's identity}\label{red:product}
Let $A=(a_{ij})$ be an $n\times n$ matrix over a field $\mathbb F$,
with $n\ge1$, and let
$\operatorname{per}(A)=\sum_{\pi\in S_n}\prod_{j=1}^n a_{j,\pi(j)}$
be its permanent, where $S_n$ is the symmetric group.
Ivanov~\cite[\S\S II, IV]{Iva17} gives an explicit construction of $4m$ vectors
$u_i,v_i,w_i,z_i\in\mathbb F^{2m}$, where $m=n^2$ and $1\le i\le m$,
such that, in the standard basis,
\begin{equation}\label{red:per}
 \operatorname{per}(A)\ =\ [\mathrm{vol}]\,\bigwedge_{i=1}^m
 (u_i\wedge v_i+w_i\wedge z_i)\,.
\end{equation}
His construction uses two identical copies of a cycle cover to
cancel the permutation signs and takes polynomial time over
$\mathbb F_p$.  The identity holds over any commutative ring,
as noted in~\cite[\S IV]{Iva17}.

\smallskip
\subsection{Proof of Theorem~\ref{main}}\label{red:finish}
Let $A$ be an $n\times n$ zero-one matrix.  For $m=n^2$, take $L=22m+6$
and $d=11m+4$ as in~\eqref{red:word}.  For a prime $p>4d+7$ with
$p\nmid F_{L+1}$, apply Ivanov's construction over $\mathbb F_p$,
followed by the construction in \S\ref{red:form}.  By~\eqref{red:wedge}
and~\eqref{red:per}, the resulting $d\times(L+2)$ matrix
$M$ over $\mathbb F_p$ satisfies
\[
 \Phi(M)\ =\ 4\cdot256^m\,\operatorname{per}(A)\quad\text{in }\mathbb F_p.
\]
Since $p$ is odd, we can divide by $4\cdot256^m$.  Lemma~\ref{sec:oracle-lemma}
thus gives $\operatorname{per}(A)$ modulo $p$ in time polynomial in $n$
and $p$ using the tiling oracle.

Choose $n+1$ such primes.  Since $F_{L+1}\le 2^L$, at most $L$ primes
divide it.  Thus it suffices to test the first $4d+7+L+n+1$ primes.
These are polynomially bounded in $n$ by the prime number theorem,
and can be found by sieving.  Each chosen prime exceeds $n$,
so their product exceeds $n!$.  The Chinese remainder theorem now
recovers $\operatorname{per}(A)$, which lies between $0$ and $n!$.

Each queried diagram has $O(p^8)$ cells.  A region of $N$ cells
has at most $3N$ adjacency edges, so its tiling count has $O(N)$
bits.  The oracle replies and the exact planar determinants thus
have polynomial bit length.  This proves hardness by Valiant's
theorem~\cite{Val79a}.  Membership in $\sharpP$ follows as in
Corollary~\ref{cor:general}.\hfill$\square$

\medskip

\section{Prescribing boundary data by a Young diagram}\label{s:staircase}

We now prove Lemma~\ref{pl:boundary}.  The key is the cancellation in
Lemma~\ref{pl:exchange}, which allows us to choose $d^2$ entries
independently.  We retain the notation of Section~\ref{s:oracle}
and work over $\mathbb F_p$.

\smallskip
\subsection{A staircase with a unique tiling}\label{pl:frozen}
Let $q\ge 2$ be an integer.  Write each even cell as
\[
 e(u,v)\ =\ (u+v,u-v),\qquad u,v\in\zz,\quad u>|v|.
\]
Start with the diagram $\lambda_0$ consisting of all cells with
$x+y<2q$ together with $b_w=e(q,-w)$ for $1\le w<q$.
Recall that at each even cell the positive edge points east if
$x\ge y$ and south if $x<y$.  The positive edges form a perfect
matching of $\lambda_0$.  Indeed, each odd cell with $x>y$ has its
partner to the west, and each with $x<y$ has its partner to the north.
See Figure~\ref{fig:paths}.

Index each row of $K_{\lambda_0}$ by the even partner of its odd cell.
Then $K=K_{\lambda_0}=I-T$, where $T_{a,b}=1$ if a negative edge from
$b$ followed by a positive edge leads to $a$, and $T_{a,b}=0$ otherwise.
The possible increments in $(u,v)$ are
\[
\begin{array}{c|ccc}
 v>0 &(-1,0)&(0,-1)&(-1,-1)\\
 v=0 &(-1,0)&(0,-1)&(1,-1)\\
 v<0 &(1,0)&(0,-1)&(1,-1).
\end{array}
\]
Only steps with endpoints in the diagram are allowed.  Since $v$
never increases and $u$ moves in one direction at fixed $v$, the
directed graph is acyclic.  Hence $K$ is unitriangular in a suitable
order.  By~\eqref{eq:kast}, $\lambda_0$ has a unique tiling, and
$G=K^{-1}=I+T+T^2+\cdots$ counts directed paths, including empty paths.

For $1\le v<q$, let $a_v=e(q,v)$ and let $f_v$ be the indicator
column of its odd neighbors in $\lambda_0$.  Its positive edge would
point east, outside the diagram, so its signed column is $-f_v$.  Define
\[
 H_{v,w}=(Gf_v)_{b_w},\qquad 1\le v,w<q.
\]
Thus $H_{v,w}$ counts paths from $a_v$ to $b_w$ whose first step
enters $\lambda_0$ (Figure~\ref{fig:paths}).  We call $H$ the
\defn{exchange matrix}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.32,>=stealth]
 % A uniquely tiled example, q=6.
 \foreach \x in {1,...,11}{
   \foreach \y in {1,...,11}{
     \pgfmathtruncatemacro{\valid}{(\x+\y<12 || (\x+\y==12 && \x<\y)) && mod(\x+\y,2)==0}
     \ifnum\valid=1
       \ifnum\x<\y
         \filldraw[fill=blue!10,draw=black!75] (\x-1,\y-2) rectangle (\x,\y);
       \else
         \filldraw[fill=black!9,draw=black!75] (\x-1,\y-1) rectangle (\x+1,\y);
       \fi
       \fill (\x-.5,\y-.5) circle (.095);
     \fi
   }
 }
 \draw[densely dashed,darkred] (0,0)--(6,6);
 \node[anchor=west] at (5.7,6.5) {$x=y$};
 \begin{scope}[shift={(15,5.5)}]
   \draw[black!50,->] (-.4,0)--(7.3,0) node[right] {$u$};
   \draw[black!50,->] (0,-5.6)--(0,5.7) node[above] {$v$};
   \draw[black!50,densely dashed] (5.8,5.8)--(0,0)--(5.8,-5.8);
   \node[above left=-2pt] at (3.9,3.9) {$u=v$};
   \node[below left=-2pt] at (3.9,-3.9) {$u=-v$};
   \foreach \u in {1,...,5}{
      \pgfmathtruncatemacro{\top}{\u-1}
      \foreach \v in {0,...,\top}{
          \fill (\u,\v) circle (.09);
          \fill (\u,-\v) circle (.09);
      }
   }
   \foreach \v in {1,...,5}{
       \fill (6,-\v) circle (.09);
       \draw[black!60,fill=white] (6,\v) circle (.115);
   }
   \foreach \a/\b/\c/\d in {6/3/5/3,5/3/4/2,4/2/4/1,4/1/3/0,3/0/2/0,2/0/3/-1,3/-1/4/-2,4/-2/5/-2,5/-2/6/-3}{
      \draw[->,line width=.85pt,darkred,shorten >=.7pt,shorten <=.7pt] (\a,\b)--(\c,\d);
   }
   \fill[darkred] (6,3) circle (.13) node[right] {$a_3$};
   \fill[darkred] (6,-3) circle (.13) node[right] {$b_3$};
   \fill[darkred] (2,0) circle (.13);
   \node[anchor=east,darkred] at (-.15,.85) {$\scriptstyle(2,0)$};
   \draw[darkred,->,thin] (-.28,.7)--(1.8,.08);
 \end{scope}
\end{tikzpicture}
\caption{Left, the unique tiling of $\lambda_0$ for $q=6$, with
even cells marked.  Right, the same even cells in $(u,v)$ coordinates
and the possible additions $a_v$ (open circles).  The path from
$a_3$ to $b_3$ last visits the line $v=0$ at $(2,0)$.}
\label{fig:paths}
\end{figure}

For two lists $S,J_0$ of the same length, each without repetitions, add
the cells $a_v$ for $v\in S$ and remove $b_w$ for $w\in J_0$.
All changes are on $x+y=2q$, so the resulting set $\lambda$ is a Young diagram.  Write
$f_S=(f_v)_{v\in S}$ for the matrix of new unsigned columns
and $b_{J_0}=(b_w)_{w\in J_0}$ for the list of removed cells.
Then $K_\lambda$ is invertible if and only if $H_{S,J_0}$ is invertible.
When this holds, on the unchanged even cells we have
\begin{equation}\label{pl:update}
 (K_\lambda^{-1})_{A,*}\ =\ G_{A,*}
  -(Gf_S)_{A,*}\,(H_{S,J_0})^{-\mathsf T}\,G_{b_{J_0},*},
\end{equation}
where $A$ is any list of these cells and $*$ denotes all columns.
Here $M^{-\mathsf T}=(M^{-1})^{\mathsf T}$.  Indeed, solving the new
system with right hand side $c$ amounts to solving
$Kx-f_S y=c$ subject to $x_{b_{J_0}}=0$.  Substituting
$x=Gc+Gf_S y$ gives $H_{S,J_0}^{\mathsf T}y=-G_{b_{J_0},*}c$.

\smallskip
\subsection{The exchange matrix}\label{pl:paths}
From now on let $q=p^4$.  Let $D(a,b)$ count paths from the origin to $(a,b)$ with steps
$(1,0)$, $(0,1)$ and $(1,1)$.  We take $D(a,b)=0$ if either index is
negative.
The generating function $1/(1-x-y-xy)$ for these Delannoy numbers
gives, for $a,b\ge0$,
\begin{equation}\label{pl:del}
 D(a,b)=\sum_{k\ge0}2^k\binom ak\binom bk,\qquad
 \sum_{j\ge0}D(a,j)z^j=\frac{(1+z)^a}{(1-z)^{a+1}}.
\end{equation}
For the first identity, write the denominator as
$(1-x)(1-y)-2xy$ and expand the reciprocal as a series in
$2xy/((1-x)(1-y))$.  By Lucas's theorem \cite{Fin47}, if $a_i,b_i$ are the base-$p$
digits of $a,b$, then
\begin{equation}\label{pl:digits}
 D(a,b)=\prod_i D(a_i,b_i)\quad\text{in }\mathbb F_p.
\end{equation}
Indeed, for $k=\sum_i k_i p^i$, Lucas's theorem splits both
binomial coefficients into products over $i$, and
$2^k=\prod_i2^{k_i}$ in $\mathbb F_p$.
Also $(1\pm z)^q=1\pm z^q$ gives
\begin{equation}\label{pl:reflect}
 D(q-1-r,b)=(-1)^b D(r,b),
 \qquad 0\le r,b<q,
\end{equation}
by comparing coefficients of $z^b$ in~\eqref{pl:del}.
For related results on these congruences, see~\cite[\S\S4--5]{Pru09}.

\smallskip

\begin{lemma}\label{pl:exchange}
For $1\le v,w<q$, with $\delta$ the Kronecker delta, we have
\begin{equation}\label{pl:exchangeeq}
\begin{aligned}
 H_{v,w}={}&\delta_{v,w}+2(-1)^v\delta_{v+w,q}\\
 &-\bigl((-1)^v+(-1)^{w-1}\bigr)
    \bigl(D(v,w-1)+D(v-1,w-1)\bigr).
\end{aligned}
\end{equation}
In particular, $H_{v,w}=\delta_{v,w}$ whenever $v,w$ have the same parity.
\end{lemma}

\begin{proof}
Split a path at its last visit $e(r,0)$ to the diagonal $v=0$.
Let $N_{v,r}$ count prefixes ending at this cell and $M_{w,r}$ count
suffixes leaving the diagonal immediately for the side $v<0$ and
ending at $b_w$.  Here $1\le r<q$, since $e(q,0)$ is absent.
Thus $H=NM^{\mathsf T}$.

The first step from $a_v$ leads to $e(q-1,v)$ or $e(q-1,v-1)$.
For each start, the remaining prefix decreases $u$, $v$, or both.
We must exclude paths touching $u=v$.  Reflecting the part after
the first contact takes the endpoint $(r,0)$ to $(0,r)$.
This is a bijection since every path to $(0,r)$ must touch the line.
For the suffix, the first step leads to $e(r,-1)$ or $e(r+1,-1)$.
In coordinates $(u,-v)$ both coordinates are now nondecreasing.
Reflecting the part before the last contact with $u=-v$ interchanges
the two coordinates of the start.  Hence
\begin{align*}
 N_{v,r}={}&D(q-1-r,v)+D(q-1-r,v-1)\\
            &-D(q-1,v-r)-D(q-1,v-r-1),\\
 M_{w,r}={}&D(q-r,w-1)+D(q-r-1,w-1)\\
            &-D(q-1,w-r)-D(q-1,w-r-1).
\end{align*}
A start on the forbidden line contributes zero by cancellation.

To evaluate the product, let $W$ be the $(q-1)\times(q-1)$ matrix
with entries
\[
 W_{v,r}\ :=\ D(v,r-1)+D(v-1,r-1).
\]
By~\eqref{pl:reflect},
\begin{equation}\label{pl:nm}
 N_{v,r}\ =\ (-1)^v W_{v,r}-\delta_{v,r},\qquad
 M_{w,r}\ =\ (-1)^{w-1}W_{r,w}-\delta_{w,r}.
\end{equation}
Indeed, the two reflected terms in $N_{v,r}$ sum to
$\delta_{v,r}$, since $D(q-1,j)=(-1)^j$ for $0\le j<q$.
For the first two terms use the Delannoy recurrence in the form
\[
 D(r,v)-D(r,v-1)\ =\ D(r-1,v)+D(r-1,v-1)\ =\ W_{v,r}.
\]
The formula for $M_{w,r}$ follows directly from~\eqref{pl:reflect}.

It remains to compute $W^2$.  The generating polynomial of row $v$ is
\[
 \sum_{r=1}^{q-1} W_{v,r}\,z^{r-1}
 \ =\ 2(1+z)^{v-1}(1-z)^{q-1-v}.
\]
Indeed, by~\eqref{pl:del} the left hand side is the truncation of
$2(1+z)^{v-1}/(1-z)^{v+1}$ to degrees at most $q-2$.  Multiplication
by $(1-z)^q=1-z^q$ gives the polynomial on the right without
changing these coefficients.  Thus, on row vectors represented by
polynomials of degree at most $q-2$, right multiplication by $W$ is
the transformation
\[
 f(z)\ \longmapsto\ 2(1-z)^{q-2}\,
 f\left(\frac{1+z}{1-z}\right).
\]
Applying it twice to $z^{v-1}$ gives
\[
 4(-2z)^{q-2}(-1/z)^{v-1}\ =\ 2(-1)^v z^{q-1-v},
\]
since $(-2)^{q-1}=1$ in $\mathbb F_p$.  Hence
$(W^2)_{v,w}=2(-1)^v\delta_{v+w,q}$.  In $NM^{\mathsf T}$
this term has the additional sign $(-1)^{v+w-1}$, equal to $1$
when $v+w=q$.  Expanding~\eqref{pl:nm} now gives~\eqref{pl:exchangeeq}.
\end{proof}

\smallskip
\subsection{Values on the bottom row}\label{pl:row}
For $1\le i\le d$, write $E_i^*=(2i-1,1)=e(i,i-1)$ and $O_i^*=(2i,1)$
in the original grid.  These are matched pairs.  Define a column
$\ell(v)$ and a row $\rho(w)$ by
\[
 \ell_i(v)=(Gf_v)_{E_i^*},\qquad \rho_j(w)=G_{b_w,O_j^*},
 \qquad 1\le i,j\le d.
\]

\smallskip
\begin{lemma}\label{pl:rank}
For $2d<v<q$, the entries $(-1)^v\ell_i(v)$ and
$(-1)^{v-1}\rho_j(v)$ are polynomials over $\mathbb F_p$ in $v$
of degrees $i-1$ and $j$, respectively.  The latter have zero
constant term.  In particular, on any $d$ indices in this range
with distinct nonzero residues modulo $p$, the columns $\ell(v)$
form a basis, and so do the rows $\rho(v)$.
\end{lemma}

\begin{proof}
Reflecting the target $(i,i-1)$ in $u=v$ as above gives
\begin{align*}
 \ell_i(v)={}&D(q-1-i,v-i+1)+D(q-1-i,v-i)\\
              &-D(q-i,v-i)-D(q-i,v-i-1).
\end{align*}
Write $t=(1+z)/(1-z)$.  By~\eqref{pl:del} and $t^q\equiv1\bmod z^q$,
\begin{align*}
 \ell_i(v)
  &=[z^v]\,z^{i-1}t^{q-i}(1-zt)\\
  &=[z^v]\,\frac{z^{i-1}(1-z)^{i-1}(1-2z-z^2)}{(1+z)^i}.
\end{align*}
The numerator at $z=-1$ is $(-1)^{i-1}2^i\ne0$.  Thus the highest
pole in the partial fraction expansion has order $i$.  For
$1\le k\le i<p$, we have
$[z^v](1+z)^{-k}=(-1)^v\binom{v+k-1}{k-1}$, where the binomial
coefficient is a polynomial of degree $k-1$ in $v$.  The polynomial
part contributes nothing for $v>2d$, proving the first assertion.

For the row $\rho(w)$, split the paths from $E_j^*$ at their last visit
to the diagonal.  The same reflection gives
\[
 \rho_j(w)=\sum_{r=1}^j
 \bigl(D(j-r,j-1)-D(j,j-1-r)\bigr)M_{w,r}.
\]
The factor in parentheses is $1$ for $r=j$.  For $w>2d$ we have,
by~\eqref{pl:nm},
$(-1)^{w-1}M_{w,r}=D(r-1,w-1)+D(r,w-1)$.
By~\eqref{pl:del}, this is a polynomial in $w$ of degree $r$,
with leading coefficient $2^r/r!$.  Its constant term is zero
since the polynomial $\sum_k 2^k\binom ak\binom zk$ at $z=-1$
equals $(-1)^a$.  This proves the second assertion.  The basis
claims follow by polynomial interpolation, after dividing the
second family of polynomials by its common factor $w$.
\end{proof}

\smallskip
\subsection{From the bottom row to the boundary of the rectangle}\label{pl:transport}
Define the column and row on the prescribed boundary by
\[
 \alpha(v)=(Gf_v)_{E},\qquad \beta(w)=G_{b_w,O}.
\]
We claim that fixed invertible linear maps take $\ell(v)$ to
$\alpha(v)$ and $\rho(w)$ to $\beta(w)$, respectively.
To see this, observe that $Gf_v$ and $G_{b_w,*}^{\mathsf T}$
satisfy the homogeneous equations of $K$ and $K^{\mathsf T}$
near $Q\cup U$.  Their right hand sides are supported on
$x+y=2q-1$ and $x+y=2q$, respectively.  Each equation determines the value
immediately above its site from the values to the left, right and
below, with missing neighbors omitted.  Thus the bottom values
through $x=L+2$ determine the second row through $x=L+1$, and
then the third row through $x=L$.

Conversely, suppose the values vanish on $U$ for a linear combination
of the columns or of the rows.  The equations in $Q$ then form a homogeneous system with
matrix $K_Q$ or $K_Q^{\mathsf T}$.  Since $p\nmid F_{L+1}$, the
values vanish on $Q$ as well.  This gives all
the bottom values except possibly the one at $(L+2,1)$ for the
rows.  That value also vanishes by the equation at $(L+1,1)$.
By Lemma~\ref{pl:rank} the bottom values span $\mathbb F_p^d$
in each case.  Thus both maps are injective between spaces of the
same dimension, proving the claim.
In particular the basis assertions of that lemma hold for
$\alpha,\beta$, and each vector depends only on the parity and the
residue modulo $p$ of its index in the range $2d<v<q$.

\smallskip
\subsection{Choosing the last antidiagonal}\label{pl:four}
For a diagram $\lambda$ containing $Q\cup U$ with $K_\lambda$
invertible, abbreviate $(K_\lambda^{-1})_{E,O}$ by $P_\lambda$.
The following is the main step of the construction.

\smallskip
\begin{prop}\label{pl:full}
For every $d\times d$ matrix $P$ over $\mathbb F_p$ there is a
diagram $\lambda$ of the form~\eqref{eq:shape} with $q=p^4$,
$K_\lambda$ invertible and $P_\lambda=P$.
\end{prop}

\begin{proof}
We use two properties of the indices in the exchange matrix.
Their parity controls the zeros in~\eqref{pl:exchangeeq}, while their
residues modulo $p$ determine the boundary vectors once the parity
is fixed.  This leaves higher digits free to determine the entries
of $P_\lambda$.

Write $\langle a,b,c,h\rangle=a+pb+p^2c+p^3h$.
For $1\le i,j,k\le d$, take
\[
 \begin{aligned}
  m_i&=\langle i,i-1,0,1\rangle,&
  r_k&=\langle 1,2k-1,1,0\rangle,\\
  t_{ij}&=\langle j,i-1,z_{ij},h_{ij}\rangle,
 \end{aligned}
\]
where the digits $0\le z_{ij}<p$ are free, and $h_{ij}\in\{2,3\}$
is chosen so that $t_{ij}$ is even.  The $m_i$ are even and the
$r_k$ odd.  All indices are distinct and lie strictly between $2d$
and $q$.  No two add to $q$, by their first digits.

Write $\mathbf m,\mathbf r,\mathbf t$ for the corresponding lists,
ordering the pairs $(i,j)$ lexicographically.  Choose the added and
removed indices in~\eqref{pl:update} to be
$S=(\mathbf t,\mathbf m)$ and $J_0=(\mathbf t,\mathbf r)$.
By Lemma~\ref{pl:exchange},
\begin{equation}\label{pl:triangular}
 H_{S,J_0}=
 \begin{pmatrix} I&J\\0&Z\end{pmatrix},
 \qquad
 Z_{ik}=-4 D(i-1,2k-1),\qquad J_{(i,j),k}=(2z_{ij}+1)Z_{ik}.
\end{equation}
Indeed the columns indexed by $\mathbf t$ use only the same-parity
case.  For the other columns, both subtractions of $1$ in
\eqref{pl:exchangeeq} involve no borrow.  In the sum of Delannoy
numbers the first digits give $D(a,0)+D(a-1,0)=2$, and the third
digits give $D(0,1)=1$ or $D(z_{ij},1)=2z_{ij}+1$, by
\eqref{pl:digits}.  The polynomials $D(i-1,y)$ have successive
degrees $0,\ldots,d-1$ with nonzero leading coefficients.
Their evaluation at the distinct residues $2k-1$ shows that $Z$
is invertible.  Thus every choice of digits gives an invertible
$K_\lambda$.

For a list of indices, use $\alpha$ for the matrix of the
corresponding columns and $\beta$ for the matrix of rows.
Since $t_{ij}$ and $m_j$ are even with the same residue modulo $p$,
\[
 \alpha(t_{ij})=\alpha(m_j),\qquad \beta(t_{ij})=\beta(m_j).
\]
In particular, all these vectors are independent of the digits $z_{ij}$.
On the other hand, by~\eqref{pl:triangular}, row $(i,j)$ of $JZ^{-1}$
is $(2z_{ij}+1)$ times the $i$-th standard basis row.

To see the effect of changing a single digit, write
\[
 (H_{S,J_0})^{-\mathsf T}\ =\
 \begin{pmatrix}I&0\\ -(JZ^{-1})^{\mathsf T}&Z^{-\mathsf T}\end{pmatrix}.
\]
By~\eqref{pl:update}, the only term of $P_\lambda$ that varies is
\[
 \alpha(\mathbf m)(JZ^{-1})^{\mathsf T}\beta(\mathbf t)
 \ =\ \sum_{i,j=1}^d (2z_{ij}+1)\,\alpha(m_i)\beta(m_j).
\]
Let $P_0$ be the boundary matrix obtained when all $z_{ij}=0$,
and write $A=(z_{ij})$.  We have proved that
\[
 P_\lambda\ =\ P_0+2\,\alpha(\mathbf m)\,A\,\beta(\mathbf m).
\]
By Lemma~\ref{pl:rank} and the change of boundary above, both
$\alpha(\mathbf m)$ and $\beta(\mathbf m)$ are invertible.
Since $p$ is odd, there is a unique choice of $A$ giving
$P_\lambda=P$.
\end{proof}

\smallskip
\subsection{Proof of Lemma~\ref{pl:boundary}}
Let $\widehat B$ denote $B$ extended by zeros to the size of $K_C$.
Since the only neighbors of $Q$ in $C$ belong to $U$, the Schur
complement of $K_Q$ in $K_\lambda$ is $D=K_C-\widehat B$.
For the diagrams in Proposition~\ref{pl:full}, both $K_\lambda$
and $K_Q$ are invertible.  Thus $D$ is invertible and
$(D^{-1})_{E,O}=P_\lambda$.

Given $X$ with $\det(I-BX)\ne0$, choose such a diagram with
$P_\lambda=X(I-BX)^{-1}$.  For a vector $c$ on $O$, let
$\widetilde c$ be its extension by zero.  Then
\[
 K_C x=\widetilde c
 \quad\Longleftrightarrow\quad
 x=D^{-1}\bigl(\widetilde c-\widehat B x\bigr)
 \quad\Longrightarrow\quad
 (I+P_\lambda B)x_E=P_\lambda c.
\]
Since $I+P_\lambda B=(I-XB)^{-1}$, we get $x_E=Xc$.
For $c=0$ this forces $\widehat B x=0$ and hence $x=0$.
Thus $K_C$ is invertible and $(K_C^{-1})_{E,O}=X$.
The diagram has $O(q^2)=O(p^8)$ cells.  All steps, including the
choice of digits, use linear algebra of size polynomial in $p$.\hfill$\square$

\medskip

\section{Final remarks and open problems}\label{s:final}

\subsection{Width of the top layer}
Suppose the top layer consists of one row $[L]\times\{1\}$.
Embed the bottom layer in the square lattice and place the top
row along $y=0$, joining its cells to the corresponding cells in
the first row of the bottom layer.  This gives a planar embedding
of the adjacency graph, so the Kasteleyn method counts the tilings
in polynomial time.  For two rows, Theorem~\ref{main} gives \ts $\sharpP$-completeness
even for the restricted bottom layers in~\eqref{eq:shape}.

\smallskip

\subsection{Temperley--Lieb (TL) immanants}\label{ss:TL}
The reductions in~\cite{PS26} and in this paper realize the same
exterior product~\eqref{red:per}.  For the TL immanants, the
complementary-minor expansion in~\cite[Lemmas~4.3, 4.4]{PS26}
selects two rows from each quartet of rows of a matrix, together
with certain fixed rows.  Regarding the four rows in a quartet
as vectors $v_1,\ldots,v_4$, their contribution is
\[
 v_1\wedge v_4-v_2\wedge v_3-2v_3\wedge v_4
 \ =\ (v_1-2v_3)\wedge v_4+v_3\wedge v_2\,.
\]
Thus each quartet realizes an arbitrary sum of two decomposable
bivectors, just as in~\eqref{red:bivector}.  In both cases the
skew-symmetric matrix of the six coefficients has Pfaffian
$-1$ for TL immanants and $36$ for domino tilings.  Both forms
are therefore nondegenerate over $\mathbb F_p$ for $p>3$.
In~\cite{PS26} the matrix entries can be prescribed directly.
For domino tilings, the additional ingredient is our construction
of boundary data for unweighted Young diagrams (Lemma~\ref{pl:boundary}).

\smallskip

\subsection{Reductions}
Our reduction uses interpolation and the Chinese remainder theorem.
Can one compute the permanent of a zero-one matrix in polynomial time
with a single query to the counting problem in Theorem~\ref{main}?
A parsimonious reduction from counting satisfying assignments of
Boolean formulas would imply $\mathrm P=\mathrm{NP}$, since a
perfect matching test decides whether a region admits a tiling.

% Keep the disclaimer with the beginning of the bibliography.
% \Needspace{15\baselineskip}
%\vskip.4cm

\textcolor{blue}{
\subsection*{AI disclaimer}
Except for this disclaimer,
this paper is fully written by ChatGPT-6 Pro in response to a single
prompt.  The author made no mathematical contribution to the paper,
made no effort to check the validity of the results, and takes
no credit for obtaining them.
}

\vfil\eject

%\newpage

\end{document}